\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\Var}{\mathrm{Var}}

\title{Independent log-mean-zero noise raises the growth rate when rare\\ in stage-structured populations}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A structured population in a fluctuating environment persists if its growth rate when rare is positive. This rate is the dominant Lyapunov exponent of a random
product of projection matrices. We consider a primitive projection matrix whose positive entries are multiplied by factors $e^{sZ}$, where the noise $Z$ is bounded, independent and identically
distributed in time, has mean zero, and may be correlated between entries in any way.

We prove that the growth rate is never below its value without noise. It is equal to that value if all entries carry the same noise, and strictly larger for every $s\ne0$ otherwise.
We give the second-order expansion in $s$ with a remainder of third order.

For the stochastic larva, pupa and adult model of flour beetles, it follows that the critical birth rate, at which the growth rate when rare vanishes, is strictly below its deterministic value unless the
three noise terms are equal. This proves a conjecture from the literature for bounded noise that is independent in time, under the conditions of the persistence theory for the model. We also give the leading term of the decrease in closed form. For noise that is correlated in time the
conjecture needs a further condition: we describe stationary noise, not equal across the stages, that leaves the critical birth rate unchanged.

The proof is short and self-contained. It rests on an identity for the total reproductive value in one time step.
\end{abstract}

\section{Introduction}

In an unstructured population the long-run growth rate is the mean of the logarithm of the yearly growth factor. If that logarithm has mean zero, the
population neither grows nor declines on average. In a stage-structured population the yearly factors act on different transitions in the life cycle, and individuals reach
the same stage along different paths. The question is what noise with mean zero on the logarithmic scale does to the growth rate then.

A persistence theory for interacting structured populations in fluctuating environments was developed in \cite{rs}. A population persists if its growth rate when rare is positive. One of
the examples there is the model of flour beetles with larvae, pupae and adults (LPA), with random factors $e^{\xi^l_t}$, $e^{\xi^p_t}$ and $e^{\xi^a_t}$ on the larval, pupal and adult classes. There is a critical birth rate that separates extinction from
persistence. If the three noise terms are equal and have mean zero, it is the deterministic one. If they are not perfectly correlated, it was conjectured in \cite{rs} that the noise always decreases the
critical birth rate. The support given there is a small-noise approximation for noise that is independent in time: its second-order term is a variance across the stages, and vanishes only if the three terms are equal \cite[(15)]{rs}.

This paper proves that statement for bounded noise that is independent in time, under the conditions of the persistence theorem of \cite{rs}, as a case of a general theorem on random products of nonnegative matrices (Theorem~\ref{thm:main}). The second-order term in the theorem is that of \cite{rs}, here for noise on each entry and with a remainder of third order. To our knowledge, the strict inequality for noise of any size, with the exact case of equality, is new. The proof is direct.
Corollary~\ref{cor:lpa} gives the LPA model, with the explicit leading term
\[
\frac{b_c(s)}{b_0}=1-\frac{s^2}{2(1+2\mu_a)}\Big(\mu_a\E(\xi^l-\xi^p)^2+\E(\xi^l-\xi^a)^2+\E(\xi^p-\xi^a)^2\Big)+O(|s|^3)
\]
of the critical birth rate for noise $s\xi$, where $\mu_a$ is the adult mortality and $b_0$ the deterministic critical value. Proposition~\ref{prop:stat} shows that independence in time cannot be replaced by stationarity.

\paragraph{Related work.} The growth rate of random products of nonnegative matrices is convex in the logarithms of the entries \cite{cohen}. Part (a) of Theorem~\ref{thm:main} can also be derived from this convexity. Small-noise approximations of the growth rate are classical in demography \cite{tul}. They describe the limit
$s\to0$, and in their usual form the noise has mean zero on the arithmetic scale, where noise tends to lower the growth rate. Here the mean is zero on the logarithmic scale, which is the convention of \cite{rs}.

\section{Main theorem}

Let $B$ be a nonnegative $n\times n$ matrix that is primitive: $B^k>0$ entrywise for some $k\ge1$. Let $\lambda>0$ be its spectral radius, $v,u>0$ the left and right Perron vectors with $v^\top u=1$, and
$E=\{(i,j):B_{ij}>0\}$. Let $Z_0,Z_1,\dots$ be independent and identically distributed random matrices with $|Z_{t,ij}|\le M$ and $\E Z_{t,ij}=0$ for $(i,j)\in E$. For $s\in\R$ let
\[
B_t(s)_{ij}=B_{ij}\,e^{sZ_{t,ij}},\qquad P_t=B_{t-1}(s)\cdots B_0(s),\qquad \gamma(s)=\lim_{t\to\infty}\frac1t\,\E\log\one^\top P_t\one .
\]
The entries of one matrix $Z_t$ may be dependent. The numbers
\[
w_{ij}=\frac{v_iB_{ij}u_j}{\lambda}
\]
are a probability vector on $E$, since $v^\top Bu=\lambda$. They are the elasticities of $\lambda$ with respect to the entries of $B$. For a probability vector $q$ on $E$ write $\Var_qz=\sum q_{ij}z_{ij}^2-(\sum q_{ij}z_{ij})^2$.

\begin{theorem}\label{thm:main}
The limit $\gamma(s)$ exists, and:
\begin{enumerate}
\item[(a)] $\gamma(s)\ge\log\lambda$ for every $s\in\R$.
\item[(b)] If there is a random variable $\zeta$ with $Z_{0,ij}=\zeta$ almost surely for all $(i,j)\in E$, then $\gamma(s)=\log\lambda$ for all $s$. Otherwise $\gamma(s)>\log\lambda$ for every $s\ne0$.
\item[(c)] There is a constant $C$ that depends on $B$ and $M$ only, such that for $|s|\le1$
\[
\Big|\gamma(s)-\log\lambda-\frac{s^2}2\,\E\,\Var_wZ_0\Big|\le C|s|^3 .
\]
\end{enumerate}
\end{theorem}

By Kingman's subadditive ergodic theorem $\gamma(s)$ is also the almost sure limit of $\frac1t\log\one^\top P_t\one$, the growth rate when rare. Primitivity is needed in (b): for $B$ with rows $(0,1)$ and $(1,0)$, independent noise on the two entries leaves the
growth rate at zero.

\section{Proof}

Fix $s$ and let $x_0=\one$ and $x_{t+1}=B_t(s)x_t$. Every row of $B$ has a positive entry, since otherwise $B^k$ would have a zero row. So $x_t>0$ entrywise.

\paragraph{The one-step identity.} Let $a_t=v^\top x_t>0$ be the total reproductive value and
\[
q_t(i,j)=\frac{v_iB_{ij}x_{t,j}}{\lambda a_t}.
\]
Then $q_t\ge0$, $q_t$ vanishes outside $E$, and $\sum q_t(i,j)=v^\top Bx_t/(\lambda a_t)=1$. From $a_{t+1}=\sum_{ij}v_iB_{ij}e^{sZ_{t,ij}}x_{t,j}$ we get
\begin{equation}\label{eq:step}
\log a_{t+1}=\log\lambda+\log a_t+\log\sum_{(i,j)\in E}q_t(i,j)\,e^{sZ_{t,ij}} .
\end{equation}

\begin{lemma}\label{lem:gain}
For a probability vector $q$ on $E$ let $g_s(q)=\E\log\sum_Eq_{ij}e^{sZ_{0,ij}}$.
\begin{enumerate}
\item[(i)] $g_s(q)\ge0$.
\item[(ii)] Let $s\neq0$ and $c>0$, and suppose that $Z_0$ is not almost surely constant on $E$. Then there is $\kappa>0$ with $g_s(q)\ge\kappa$ for all $q$ with $q_{ij}\ge c$ on $E$.
\item[(iii)] $|g_s(q)-\frac{s^2}2\E\Var_qZ_0|\le\frac43M^3|s|^3$ for all $q$ and $s$.
\end{enumerate}
\end{lemma}

\begin{proof}
By Jensen's inequality for the exponential function,
\begin{equation}\label{eq:jensen}
\log\sum_Eq_{ij}e^{sZ_{0,ij}}-s\sum_Eq_{ij}Z_{0,ij}\ge0 ,
\end{equation}
and the second sum has mean zero. This is (i). For (ii), the set of admissible $q$ is compact, and if it is empty there is nothing to prove. The function $g_s$ is continuous by dominated convergence, since the integrand is bounded by $|s|M$. So it attains its
minimum at some $q$. If the minimum were zero, equality would hold in \eqref{eq:jensen} almost surely, and as $q>0$ on $E$ and the exponential function is strictly convex, $Z_0$ would be constant on $E$ almost surely.
For (iii) fix $z$ with $|z_{ij}|\le M$ and let $h(s)=\log\sum q_{ij}e^{sz_{ij}}$. Then $h(0)=0$, $h'(0)=\sum q_{ij}z_{ij}$, $h''(0)=\Var_qz$, and $h'''(s)$ is the third central moment of $z$ under a probability vector, so $|h'''|\le(2M)^3$. Taylor's
formula and expectation give (iii).
\end{proof}

\begin{lemma}\label{lem:cone}
\begin{enumerate}
\item[(i)] For every $s$ there is $c>0$ with $q_t(i,j)\ge c$ for all $t\ge k$, all $(i,j)\in E$ and all realizations of the noise.
\item[(ii)] There are $C>0$ and $r\in(0,1)$ that depend on $B$ and $M$ only, with $|q_t(i,j)-w_{ij}|\le C(|s|+r^t)$ for all $t\ge0$, $|s|\le1$, $(i,j)\in E$ and all realizations of the noise.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) We have $e^{-|s|M}B\le B_t(s)\le e^{|s|M}B$ entrywise. Let $\epsilon>0$ be the smallest entry of $B^k$, and $v_{\max}$ the largest entry of $v$. For $t\ge k$,
\[
x_{t,i}\ge e^{-k|s|M}\epsilon\sum_jx_{t-k,j}\ge\frac{e^{-k|s|M}\epsilon}{v_{\max}}\,a_{t-k},\qquad a_t\le e^{k|s|M}v^\top B^kx_{t-k}=e^{k|s|M}\lambda^ka_{t-k} .
\]
So $x_{t,i}/a_t$ is bounded below by a positive constant, and so is $q_t(i,j)=v_iB_{ij}x_{t,j}/(\lambda a_t)$ on $E$.

(ii) Let $y_t=x_t/a_t$, so $v^\top y_t=1$, and use the norm $\|y\|=\sum_iv_i|y_i|$. Let $A=B/\lambda$. Since $v^\top A=v^\top$ and $A\ge0$, $\|Ay\|\le\|y\|$. There is $\eta\in(0,1)$ with $A^k\ge\eta\,uv^\top$ entrywise. If $v^\top d=0$, then $A^kd=(A^k-\eta\,uv^\top)d$,
and the matrix in brackets is nonnegative with left eigenvector $v$ and eigenvalue $1-\eta$, so $\|A^kd\|\le(1-\eta)\|d\|$. Next, $|B_t(s)-B|\le C_0|s|B$ entrywise with $C_0=e^MM$ for $|s|\le1$. Hence $\|B_t(s)y_t-By_t\|\le C_0|s|\lambda$, and the same bound holds for
$|v^\top B_t(s)y_t-\lambda|$. With $v^\top B_t(s)y_t\ge e^{-M}\lambda$ and $y_{t+1}=B_t(s)y_t/(v^\top B_t(s)y_t)$ this gives $\|y_{t+1}-Ay_t\|\le C_1|s|$. Let $D_t=\|y_t-u\|$. Since $Au=u$ and $v^\top(y_t-u)=0$, we obtain
\[
D_{t+1}\le D_t+C_1|s|,\qquad D_{t+k}\le(1-\eta)D_t+kC_1|s| .
\]
Therefore $D_t\le C(|s|+r^t)$ with $r=(1-\eta)^{1/k}$, and $|q_t(i,j)-w_{ij}|\le\frac{v_iB_{ij}}{\lambda v_j}D_t$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The vector $q_t$ is a function of $Z_0,\dots,Z_{t-1}$ and is independent of $Z_t$. By \eqref{eq:step} and Fubini's theorem,
\begin{equation}\label{eq:sum}
\E\log a_t=\log a_0+t\log\lambda+\sum_{\tau<t}\E\,g_s(q_\tau) .
\end{equation}
\emph{The limit.} Let $A_t=\E\log\one^\top P_t\one$. The sum of the entries is submultiplicative on nonnegative matrices, and the noise is independent and identically distributed in time, so $A_{t+t'}\le A_t+A_{t'}$. The ratio of $\one^\top x_t=\one^\top P_t\one$ and $a_t$ is bounded above
and below by positive constants, so $A_t\ge t\log\lambda-O(1)$ by \eqref{eq:sum} and Lemma~\ref{lem:gain}(i). By Fekete's lemma $A_t/t$ converges to a real number $\gamma(s)$, and $\gamma(s)=\lim\frac1t\E\log a_t$.

\emph{(a)} follows from \eqref{eq:sum} and Lemma~\ref{lem:gain}(i).

\emph{(b)} If $Z_0=\zeta$ on $E$ almost surely, then $g_s(q)=s\,\E\zeta=0$ for all $q$, and $\gamma(s)=\log\lambda$. Otherwise, for $s\ne0$, Lemma~\ref{lem:cone}(i) and Lemma~\ref{lem:gain}(ii) give $g_s(q_\tau)\ge\kappa>0$ for all $\tau\ge k$, so
$\gamma(s)\ge\log\lambda+\kappa$.

\emph{(c)} The function $q\mapsto\E\Var_qZ_0$ is Lipschitz on probability vectors, with a constant that depends on $M$ and $n$. By Lemma~\ref{lem:gain}(iii) and Lemma~\ref{lem:cone}(ii), for $|s|\le1$,
\[
\Big|g_s(q_\tau)-\frac{s^2}2\,\E\Var_wZ_0\Big|\le C|s|^3+Cs^2(|s|+r^\tau) .
\]
Averaging over $\tau<t$ and letting $t\to\infty$ gives (c).
\end{proof}

\begin{remark}\label{rem:unif}
If $B$ depends continuously on a parameter in a compact set, with $E$ and $k$ fixed, then $\lambda$, $u$, $v$, the smallest entry of $B^k$ and $\eta$ can be chosen to be continuous or uniform in it, and the constant $C$ in (c) is uniform.
\end{remark}

\section{The critical birth rate in the LPA model}

At low density the stochastic LPA model of \cite{rs} is the linear system
\begin{equation}\label{eq:lpa}
L_{t+1}=b\,e^{s\xi^l_t}A_t,\qquad P_{t+1}=(1-\mu_l)\,e^{s\xi^p_t}L_t,\qquad A_{t+1}=e^{s\xi^a_t}\big(P_t+(1-\mu_a)A_t\big),
\end{equation}
with birth rate $b>0$ and mortalities $\mu_l,\mu_a\in(0,1)$. We write the noise as $s\xi$, with bounded triples $\xi_t=(\xi^l_t,\xi^p_t,\xi^a_t)$ that are independent and identically distributed in time and have mean zero. The projection matrix is primitive,
since the life cycle has a cycle of length three and a loop at the adults. Let $\gamma(b,s)$ be the growth rate of \eqref{eq:lpa} and $b_0=\mu_a/(1-\mu_l)$. For $s=0$ the spectral radius is one exactly at $b=b_0$.

\begin{corollary}\label{cor:lpa}
\begin{enumerate}
\item[(a)] For every $s$ there is exactly one $b_c(s)>0$ with $\gamma(b_c(s),s)=0$, and $\gamma(b,s)$ has the sign of $b-b_c(s)$.
\item[(b)] If $\xi^l=\xi^p=\xi^a$ almost surely, then $b_c(s)=b_0$. Otherwise $b_c(s)<b_0$ for every $s\ne0$.
\item[(c)] As $s\to0$,
\[
\frac{b_c(s)}{b_0}=1-\frac{s^2}{2(1+2\mu_a)}\Big(\mu_a\E(\xi^l-\xi^p)^2+\E(\xi^l-\xi^a)^2+\E(\xi^p-\xi^a)^2\Big)+O(|s|^3) .
\]
\end{enumerate}
\end{corollary}

\begin{proof}
(a) Each entry of $P_t$ is a sum over paths through the life cycle, and a path that contains $j$ births contributes a factor $b^j$. So $A_t=\E\log\one^\top P_t\one$ is a convex and nondecreasing function of $\beta=\log b$, and so is $\gamma=\lim A_t/t$. By Theorem~\ref{thm:main}(a),
$\gamma(b,s)\ge\log\lambda(b)$, which tends to infinity with $b$. For $b=0$ the products contain at most two steps outside the adult loop, so $A_t/t\to\log(1-\mu_a)+s\,\E\xi^a=\log(1-\mu_a)<0$. Choose $t$ with $A_t<0$ at $b=0$. Since $\gamma\le A_t/t$ by subadditivity and $A_t$ is continuous in $b\ge0$,
$\gamma(b,s)<0$ for small $b$. A finite convex nondecreasing function of $\beta$ that takes negative and positive values has exactly one zero and changes sign there.

(b) At $b=b_0$ we have $\lambda=1$. If the three terms are equal, $\gamma(b_0,s)=0$ by Theorem~\ref{thm:main}(b). If not, $\gamma(b_0,s)>0$, and $b_c(s)<b_0$ by (a).

(c) At $b=b_0$ the Perron vectors are proportional to $v=(1-\mu_l,1,1)$ and $u=(b_0,\mu_a,1)$, in the order larvae, pupae, adults. The weights $w$ are $\frac{\mu_a}{1+2\mu_a}$ on births, $\frac{\mu_a}{1+2\mu_a}$ on the
transition from larvae to pupae, and $\frac{\mu_a}{1+2\mu_a}+\frac{1-\mu_a}{1+2\mu_a}=\frac1{1+2\mu_a}$ on the two entries that carry $\xi^a$. With $\Var_wz=\sum_{e<e'}w_ew_{e'}(z_e-z_{e'})^2$,
\[
V:=\E\Var_w\xi=\frac{\mu_a^2\,\E(\xi^l-\xi^p)^2+\mu_a\E(\xi^l-\xi^a)^2+\mu_a\E(\xi^p-\xi^a)^2}{(1+2\mu_a)^2} .
\]
By Theorem~\ref{thm:main}(c) and Remark~\ref{rem:unif}, $\gamma(b,s)=\log\lambda(b)+\frac{s^2}2V(b)+O(|s|^3)$ uniformly for $b$ near $b_0$, where $V(b)$ is smooth and $V(b_0)=V$. For fixed $b<b_0$ close to $b_0$ the right side is negative for small $s$, so $b<b_c(s)\le b_0$ by (a) and (b), and $b_c(s)\to b_0$. The derivative of $\log\lambda$ with respect to $\log b$ is the weight of the births, $\frac{\mu_a}{1+2\mu_a}$ at $b_0$. So the zero
satisfies first $\log\frac{b_c(s)}{b_0}=O(s^2)$ and then $\frac{\mu_a}{1+2\mu_a}\log\frac{b_c(s)}{b_0}=-\frac{s^2}2V+O(|s|^3)$, which is the claim.
\end{proof}

Under the hypotheses of \cite[Theorem 5.2]{rs}, in particular positive cannibalism coefficients and $(1-\mu_a)e^{s\xi^a_t}\le1-\delta$ for some $\delta>0$, the sign of $\gamma$ decides between extinction and persistence in the nonlinear model. Then $b_c(s)$ is the critical birth rate for persistence, and
Corollary~\ref{cor:lpa}(b) is the conjecture of \cite{rs} for noise that is independent in time. It includes terms that are perfectly correlated but have different amplitudes. The decrease in (c) does not depend on the larval mortality. Figure~\ref{fig} compares (c) with simulations.

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[width=0.62\linewidth, height=0.42\linewidth, xlabel={noise amplitude $s$}, ylabel={$b_c(s)/b_0$}, xmin=0, xmax=0.63, ymin=0.52, ymax=1.03,
  tick label style={font=\footnotesize}, label style={font=\footnotesize}, legend style={font=\scriptsize, draw=none, at={(1.03,0.5)}, anchor=west}, legend cell align=left]
\addplot[black, only marks, mark=*, mark size=1.7pt] table[x=s,y=sim]{data/crit_common.csv.tex};
\addplot[blue!70!black, only marks, mark=square*, mark size=1.7pt] table[x=s,y=sim]{data/crit_recruitment.csv.tex};
\addplot[orange!85!black, only marks, mark=triangle*, mark size=2.2pt] table[x=s,y=sim]{data/crit_adult.csv.tex};
\addplot[green!45!black, only marks, mark=diamond*, mark size=2.2pt] table[x=s,y=sim]{data/crit_independent.csv.tex};
\addplot[black, domain=0:0.63, samples=2]{1};
\addplot[blue!70!black, domain=0:0.63, samples=60]{1-0.375*x^2};
\addplot[orange!85!black, domain=0:0.63, samples=60]{1-0.5*x^2};
\addplot[green!45!black, domain=0:0.63, samples=60]{1-1.25*x^2};
\legend{equal noise, births only, adults only, three independent terms}
\end{axis}
\end{tikzpicture}
\caption{Critical birth rate of \eqref{eq:lpa} relative to its value without noise, for $\mu_a=0.5$ and noise terms with values $\pm1$. Markers: zero of the simulated growth rate (4000 runs of 1500 time steps, with the weighted noise sum, which has mean zero, subtracted to reduce the variance; for equal noise this makes the value exact). Curves: the second-order formula of
Corollary~\ref{cor:lpa}(c).}
\label{fig}
\end{figure}

\section{Noise that is correlated in time}

Part (a) of Theorem~\ref{thm:main} extends to stationary noise. The strict inequality in (b) and the expansion (c) do not, and neither does Corollary~\ref{cor:lpa}(b).

\begin{proposition}\label{prop:stat}
Let $(Z_t)$ be stationary with $|Z_{t,ij}|\le M$ and $\E Z_{t,ij}=0$ on $E$. Then $\liminf_t\frac1t\E\log\one^\top P_t\one\ge\log\lambda$ for every $s$. There is bounded stationary noise for \eqref{eq:lpa} with mean zero, whose three terms are not almost surely equal, such that the growth rate at $b_0$ is zero for
every $s$, so that the critical birth rate is $b_0$.
\end{proposition}

\begin{proof}
Write $\one^\top P_t\one=\sum_\pi c_\pi e^{sS_\pi}$ as a sum over paths of length $t$ in the graph of $B$, where $c_\pi$ is the product of the entries of $B$ and $S_\pi$ the sum of the noise along the path. The numbers $c_\pi$ are not random and $\sum_\pi c_\pi=\one^\top B^t\one$. By Jensen's inequality
$\log\one^\top P_t\one\ge\log\one^\top B^t\one+s\sum_\pi c_\pi S_\pi/\one^\top B^t\one$, and the last sum has mean zero. This gives the first claim.

For the second, let the random variables $\alpha_t,\beta_t$, $t\ge-1$, be mutually independent, bounded and not constant, with mean zero, the $\alpha_t$ identically distributed and the $\beta_t$ identically distributed, and put
\[
\xi^l_t=\beta_t-\alpha_{t-1},\qquad\xi^p_t=\alpha_t-\beta_{t-1},\qquad\xi^a_t=\alpha_t-\alpha_{t-1} .
\]
With $D_t=\mathrm{diag}(e^{s\beta_t},e^{s\alpha_t},e^{s\alpha_t})$ the matrix of \eqref{eq:lpa} at time $t$ is $D_tBD_{t-1}^{-1}$. The products telescope, $P_t=D_{t-1}B^tD_{-1}^{-1}$, and the growth rate is $\log\lambda(b)$ for every $b$ and $s$.
\end{proof}

In this example the pairwise correlations of the three terms are strictly less than one. The noise is ergodic, and $(1-\mu_a)e^{s\xi^a_t}$ stays below one by a fixed amount if $|s|(\sup\alpha_t-\inf\alpha_t)<-\log(1-\mu_a)$. For such $s$, constant habitat size and positive cannibalism
coefficients the hypotheses of \cite[Theorem 5.2]{rs} hold, and the critical birth rate of the nonlinear model is $b_0$. This suggests that for stationary noise the conjecture needs a condition beyond imperfect correlation. Independence in time, which is assumed in the
small-noise approximation of \cite{rs}, is sufficient.

\section{Scope and checks}\label{sec:checks}

The noise is bounded. The theorem concerns the growth rate when rare, and the link to persistence is the one of \cite{rs}. The sign of the effect depends on the scale on which the noise has mean zero. If $e^{sZ}$ has mean one instead and the noise is independent in time, then $\E P_t=B^t$, the entries of $B$ are the mean rates, and
$\gamma(s)\le\log\lambda$ by Jensen's inequality.

The scripts in \cite{repo} check the strict inequality of Theorem~\ref{thm:main}(b) on random matrices with four stages and Gaussian noise, which is outside the bounded case, the example of Proposition~\ref{prop:stat}, and the values in Figure~\ref{fig}. 

Theorem~\ref{thm:main} is proved in Lean~4 with Mathlib, with the standard axioms only: the existence of the limit and parts (a), (b) and (c), where the constant in (c) may depend on the distribution of the noise. For the matrix \eqref{eq:lpa} it is also proved there that
the growth rate at $b_0$ is zero if the three noise terms are equal, and that otherwise there is some $b_1<b_0$ such that the growth rate is positive for all $b>b_1$. The uniqueness of $b_c(s)$, its expansion in Corollary~\ref{cor:lpa}(c) and Proposition~\ref{prop:stat} are proved in this paper only.
The files are in the directory \texttt{laif/noise-growth} of \cite{repo}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. The
scripts and Lean files that check parts of the results are in the repository \cite{repo}.

\end{document}